%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,tabularx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{HTML}{263D57}
\definecolor{links}{HTML}{20516F}
\definecolor{citegreen}{HTML}{186047}
\usepackage[unicode,colorlinks,linkcolor=links,citecolor=citegreen,
  urlcolor=links,bookmarksnumbered,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Computing Sato–Tate Groups and Connected Monodromy Fields of Abelian Varieties},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={Deterministic algorithms in arithmetic geometry},
  pdfkeywords={abelian varieties, Sato–Tate groups, algebraic monodromy, Hodge tensors},
  pdflang={en-US}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\GK}[1]{\mathcal{G}_{#1}}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Zar}{\mathrm{Zar}}

\newcommand{\kconn}[1]{#1^{\mathrm{conn}}_A}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\USp}{USp}
\DeclareMathOperator{\ST}{ST}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Hdg}{Hdg}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\Hom}{Hom}

\title{Computing Sato--Tate Groups and\\
  Connected Monodromy Fields of Abelian Varieties}
\author{Kun He\\[-1pt]
  \small Renmin University of China\\[-1pt]
  \small\texttt{\href{mailto:hekun2023@ruc.edu.cn}{hekun2023@ruc.edu.cn}}
  \and Wenjie Jian\\[-1pt]
  \small Beijing Institute of Technology\\[-1pt]
  \small\texttt{\href{mailto:1120233310@bit.edu.cn}{1120233310@bit.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given projective equations and a polarization for an abelian variety over a
number field, we give a deterministic algorithm to compute its Sato--Tate
group and the smallest extension over which algebraic monodromy is connected.
The output includes real algebraic equations in the unitary symplectic
group and a rational model of the full monodromy group at every prime.
The Mumford--Tate theorem in a preprint by OpenAI lets us compare two
computable bounds on the dimension of monodromy. Stabilizers of motivated
tensors give upper bounds, while degrees of successive division fields
give lower bounds that eventually meet them. A second stopping test removes extraneous
components, after which conjugating the geometric constructions of the
tensors gives the component map. Over a finitely generated field of
characteristic zero and positive transcendence degree, geometric
monodromy and two closed fibers with residue fields linearly disjoint
over the field of constants suffice for the calculation.
\end{abstract}
\input{sections/introduction}
\input{sections/algorithm}
\input{sections/tensors}
\input{sections/torsion}
\input{sections/components}
\input{sections/compact}
\input{sections/families}
\input{sections/applications}
\begingroup
\small
\raggedright
\let\startrefs\thebibliography
\renewcommand{\thebibliography}[1]{\startrefs{#1}\setlength{\itemsep}{3pt}}
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:intro}

Consider the elliptic curve $y^2=x^3-x$ over $\Q$. The automorphism
$(x,y)\mapsto(-x,iy)$ gives an operator $J$ on rational homology.
On each rational Tate module, Galois over $\Q(i)$ commutes with $J$.
Over $\Q$, it preserves the pair $\{J,-J\}$. The two conditions have the same infinitesimal content.
They describe different groups, and the extra component over $\Q$
accounts for half of the primes in the limiting trace distribution.
Even the distinction between fixing $J$ and fixing $J\otimes J$
matters in a computation by tensors.

For an arbitrary abelian variety, there need be no convenient list of
endomorphisms playing the role of $J$. One can use Hodge tensors of
higher degree, provided one can find enough of them and determine how
Galois acts on them. These are separate computational problems. A
procedure that produces genuine tensors indefinitely still needs a way to
recognize when its list suffices. A list of rational vectors, on its own,
does not specify their Galois conjugates.

Gallese, Goodson and Lombardo identify the problem of computing the
Sato--Tate group in general \cite[abstract and p.~3]{GGL}.
Gallese and Lombardo raise the corresponding issue for the connected
monodromy field \cite[p.~2]{GL}. We give a single terminating procedure
for both problems. It takes equations as input and works in arbitrary
dimension.

\subsection{Results}

Let $K$ be a finitely generated field of characteristic zero and let
$A/K$ be an abelian variety of dimension $g>0$. Write
$\GK K=\Gal(\overline K/K)$ and let
\[
  \rho_\ell:\GK K\longrightarrow\GL(T_\ell A),\qquad
  G_\ell=\overline{\rho_\ell(\GK K)}^{\,\Zar}
          \ \subseteq\ \GL(V_\ell A),\qquad
  V_\ell A=T_\ell A\otimes_{\Z_\ell}\Q_\ell .
\]
We use covariant Tate modules. A polarization over $K$ gives a symplectic
similitude representation with multiplier $\nu=\chi_\ell$, the cyclotomic
character. In a complex realization put $V=H_1(A(\C),\Q)$ and denote the
polarization form by $\psi$, with the Betti Tate line trivialized.
Following \cite[Definition~2.1.1]{GGL} over number fields, we use the
same convention for all $K$ considered here. The group $\ST(A/K)$ is
a maximal compact subgroup of the complex points of the multiplier
kernel of $G_\ell$ after passage to $\C$ via an embedding $\Q_\ell\hookrightarrow\C$. We specify the compact subgroup up to
conjugacy inside $\USp(2g)=\Sp_{2g}(\C)\cap\mathrm U(2g)$.

\begin{theorem}\label{thm:main}
There is a deterministic Turing algorithm with the following input and
output. The input consists of a finite presentation of $K$ as above,
projective equations for an abelian variety $A/K$ of positive dimension,
and a polarization over $K$, which may be the one from the embedding.
The algorithm returns
\begin{enumerate}
\item rational equations in a Betti marking for a group
$M\subseteq\GSp(V,\psi)$ and its identity component $D$, with
\[
      M_{\Q_\ell}=G_\ell\quad\text{for every prime }\ell,\qquad
      D=\MT(A),
\]
where the comparisons use that marking,
\item polynomial equations over $\R\cap\Qbar$ in the real and imaginary
parts of the entries of a representative of $\ST(A/K)$ in $\USp(2g)$,
up to $\USp(2g)$-conjugacy, and
\item a finite Galois extension $\kconn K/K$ and the isomorphism
$\Gal(\kconn K/K)\simeq\pi_0(M)$ inducing the component map of
$\rho_\ell$ for every $\ell$. For every finite extension
$F/K$ in $\overline K$ and every $\ell$, the monodromy group of $A_F$
is connected if and only if $\kconn K\subseteq F$.
\end{enumerate}
The algorithm can also compute the joint algebraic monodromy group
with any given finite Galois quotient of $\GK K$.
\end{theorem}

Here $\pi_0$ denotes geometric components with their group law. They
are individually defined over $\Q$ in the output. We give equations
for them and identify the corresponding components of the compact group.
In particular the field in (iii), also denoted $K(\varepsilon_A)$, is
the smallest field giving connected monodromy, even if one allows
arbitrary algebraic extensions in the minimality assertion.
The theorem computes Zariski closures. It makes no claim to compute the
infinite integral Galois images.

Over a number field we choose an embedding in $\C$ by isolating algebraic
roots. In positive transcendence degree the marking uses a fiber over a
number field on a smooth model. Transport along a complex path identifies
this marking with a generic fiber for any embedding extending the chosen
embedding of the constants. We specify the path ambiguity in
\cref{sec:marking}. No coordinates of transcendental points are required
by the algorithm.

\subsection{Two stopping tests}

First suppose that $K$ is a number field. At a finite stage of the
algorithm we have a list of rational Hodge tensors and its pointwise
stabilizer $S$. For an integer $r\geq 2$, let $K_r=K(A[2^r])$.
The inequalities governing the search are
\begin{equation}\label{eq:bounds}
  \log_2[K_{r+1}:K_r]\ \leq\ \dim D\ \leq\ \dim S .
\end{equation}
The right side can be computed by differentiating equations in Betti
coordinates. The left side needs only a degree of a finite extension.
In particular the algorithm never has to match a torsion basis to a
Betti basis.

Andr\'e's theorem on motivated classes supplies a geometric enumeration
that makes the upper bound sharp. Bogomolov's openness theorem makes
the lower bound sharp for all sufficiently large $r$. The
Mumford--Tate theorem for abelian varieties in the preprint of
OpenAI \cite[Theorem~1.1]{MT} identifies the two limiting dimensions.
The first equality of the bounds certifies $S^\circ=D$. It gives no
certificate for $S=D$, as the example of $J\otimes J$ suggests.
We therefore keep $D$ fixed and continue adding tensors until an
equality test on algebraic sets gives $S=D$.

At this point each tensor comes with a recipe made of varieties, maps,
cycles and rational cohomology operations. To find a component we
conjugate those data and run the recipes again, always in the original
Betti marking of $A$. The equations sending the first tuple to the
second cut out one coset of $D$. Their finite union gives $M$.
The stabilizer of the original tuple in the finite Galois group of
the data gives $\kconn K$.

For a field of positive transcendence degree we compute the monodromy
of the family along topological loops. We supplement it by the two
arithmetic monodromy groups of closed fibers. Linear disjointness of the
residue fields over the constant field implies a product decomposition
of the arithmetic fundamental group. For each fixed finite
quotient, combining these three groups takes the image closure
of \emph{one} multiplication map.
Neither closed fiber has to be certified as having generic monodromy.

\subsection{Relation to earlier work}

The field in \cref{thm:main} and its independence of $\ell$ go back to
Serre \cite[Theorem~2.11 and Corollary~2.12]{SZ}. Cantoral-Farf\'an
and Commelin \cite[\S3]{CFC} deduce the algebraic Sato--Tate
conjecture from Mumford--Tate comparison for abelian motives.
Gallese, Goodson and Lombardo \cite[Theorem~2.2.2]{GGL} describe the
$\ell$-adic group on points by prescribing the action on a finite
space of tensors. They carry out explicit computations for the
Jacobians $J_m$ of $y^2=x^m+1$, which they call Fermat Jacobians. Gallese and Lombardo \cite[Theorem~1.3 and Remarks~1.4--1.5]{GL}
describe a period criterion in the CM case. Their discussion on
pp.~3--4 distinguishes recognition of algebraic numbers from certification
of the identities involving them. We compute the Betti data by
semialgebraic triangulation, real closed field tests and rational
linear algebra.

\begin{table}[t]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Method & Data used & Scope of the computation\\
\midrule
Zywina \cite[\S1.6]{Zywina} &
Two Frobenius polynomials satisfying rank and splitting conditions &
Root datum and weights for the connected group, under the comparisons
in that work\\[4pt]
Gallese--Goodson--Lombardo \cite[\S3]{GGL} &
The exponent $m$ for $J_m$, using explicit formulas for the tensor action &
Components as well as the connected part\\[4pt]
Gallese--Lombardo\newline \cite[\S1]{GL} &
CM data and periods in an eigenbasis &
Connected monodromy field, with computations for CM Jacobians\\[4pt]
\Cref{thm:main} &
Projective equations and polarization &
Full group, compact representative and connected monodromy field in all dimensions\\
\bottomrule
\end{tabularx}
\caption{Inputs and outputs of related computations. Each closed fiber
in our reduction supplies a complete number-field problem with its
own defining equations.}\label{tab:prior}
\end{table}

Zywina \cite[Theorems~1.1 and 1.6, \S1.6]{Zywina} works with Frobenius
polynomials under his Conjectures~4.3 and~4.5. Knowledge of the rank
and the order of the Weyl group permits a deterministic search for a
suitable pair of primes in that setting. Our stopping tests use neither
integer. The different inputs are summarized in \cref{tab:prior}.

The rational coset construction also occurs in the proof of
\cite[Theorem~9.8, pp.~72--73]{VII}. Goel
\cite[Theorem~8.1]{GoelM} describes the component quotient for mixed
motives over finitely generated fields at the primes covered there,
including $2$. Over number fields \cite[Corollary~8.3]{GoelM} describes
the period orbit. A separate result \cite[Theorem~1.2]{GoelP} gives
an algorithm for algebraic relations among periods supplied as
absolutely convergent Kontsevich--Zagier integrals. We use neither a period-relation
algorithm nor a comparison theorem for general motives. Our contribution
is to obtain a sufficient list and its action from equations, with
stopping tests for both dimension and components, and to make the
compact and function-field constructions effective. The distribution
theorem in \cite{VII} is used only in \cref{sec:applications} to interpret
the resulting Haar moments.

%% file: sections/algorithm.tex
\section{The number-field algorithm}\label{sec:algorithm}

We first specify the finite data used throughout the paper. We then
give the number-field procedure and prove it using three propositions.
Their proofs occupy \cref{sec:tensors,sec:torsion,sec:components}.
The final passage from $M$ to a compact group works over either type of
ground field.

\subsection{Data and elementary operations}\label{sec:data}

We work on promised inputs. A field is given by a transcendence basis
over a number field and a finite separable extension in primitive-element
form. Elements have exact expressions in these generators.
Finite output extensions are given by defining polynomials, with
automorphisms specified on generators. A finite quotient is given by
a finite Galois extension $E/K$ with its group $\Delta$.
An identification with a subfield of a fixed algebraic closure is
understood up to choice of embedding, as in \cite[\S7.1]{PTvL}.

We use polynomial factorization and linear algebra over the presented
fields. To recall why the transcendental case is effective, factorization
over a rational function field reduces by clearing denominators and
taking primitive parts to multivariate factorization over a number
field. Over a finite separable extension, take a square-free monic
polynomial, translate its variable by an integer multiple of a primitive
element and form the norm to the ground field. Try integers until this
norm is square-free. Only finitely many translations give coincidences
between roots belonging to distinct embeddings, since the translated
roots have distinct slopes across embeddings. Factoring the norm and
taking gcds upstairs separates the irreducible factors. Indeed each
root of the norm then belongs to a unique conjugate polynomial, so two
roots in the original translated factor that are conjugate downstairs
are already conjugate over the extension. This also permits successive
construction of splitting fields and enumeration of automorphisms.

For affine algebraic sets we use Gr\"obner bases, elimination, radical
ideals and decomposition into geometric components. For elimination
and radicals over finitely generated fields see \cite[\S3.1]{DJK}. We use an inverse determinant coordinate in
$\GL$, so that closure and ideal tests are taken there. All groups are
reduced, and an algebraic group in characteristic zero is smooth.
Its geometric irreducible components are its connected components,
since translates of the component through the identity are disjoint.
The component containing the identity descends to the field of
definition. For an ideal defined over $\Q$ the reduced Gr\"obner
basis in a fixed order is invariant under the coefficient Galois
group, by uniqueness.

Here is one way to make the component calculation explicit. For
a smooth affine variety over a number field, count the connected
components of its complex points. This uses compatible triangulation
of a compactification with the boundary, followed by the elementary
retraction in \cref{sec:marking}. Analytic and geometric connected
components agree \cite[Theorem~21.1, degree zero]{LEC}. Smoothness
ensures that these are precisely the geometric irreducible components.
If there are $h$ of them, enumerate $h$ polynomials over $\Qbar$ giving
pairwise orthogonal nonzero idempotents in the coordinate ring with
sum one. The checks are ideal tests. Such a tuple exists by the
Chinese remainder theorem since the components over $\Qbar$ are
open and closed. The level set where each idempotent equals one
gives a component. This computation also tests geometric integrality
for the smooth affine base varieties used below.

A projective embedding supplies an ample class. More generally the
polarization can be specified by a very ample multiple and its positive
integer scale, allowing an embedding over a specified finite extension
whose polarization descends. Every polarization admits this form of
presentation by the definition over an algebraic closure
\cite[Ch.~I, \S11]{AV}. Only its rational alternating form is needed.
In particular we do not require a principal polarization or a line
bundle representing the polarization over $K$ itself. On the complex
torus the hyperplane class in $H^2=\bigwedge^2 H^1$ gives this form after
division by the scale. The pairing on $T_\ell A$ agrees under comparison
up to the convention for the generator of the Tate line
\cite[Ch.~I, \S12 and Example~13.3]{AV}. Thus on $V$ we have a morphism
\begin{equation}\label{eq:polar}
   \psi:V\otimes V\longrightarrow\Q(1),\qquad
   V\xrightarrow{\ \sim\ } V^\vee(1).
\end{equation}
It is equivariant after every $\ell$-adic comparison. A change of sign
of the Tate generator will have no effect. We choose a rational
symplectic basis by elimination.

The group law and origin may be supplied. If omitted, enumerate
$K$-points for the origin and regular maps for addition and inversion
until the commutative group diagrams hold. A map is specified on a
finite affine open cover by regular coordinate functions with
denominators invertible on the charts. The cover, the image equations,
agreement and the diagrams are verifiable by polynomial identities and
emptiness tests. Every existing map has such a presentation after
refinement. This search terminates by the input promise. Two choices
of origin are related by translation, and rigidity makes a pointed
isomorphism a group isomorphism \cite[Ch.~I, Corollary~1.2]{AV}.
Translation acts trivially on homology and preserves the polarization
class. This explains why the search is harmless for the stated outputs.

\subsection{A pointwise stabilizer}

For $n\geq 1$ put $W_n=\End(V^{\otimes n})$ with the conjugation
action $x\cdot t=x^{\otimes n}t(x^{\otimes n})^{-1}$. Let $\Hdg(W_n)$ be
the rational vectors of type $(0,0)$. We will need equality of groups
in the next lemma, including any finite components of a stabilizer.

\begin{lemma}\label[lemma]{lem:balanced}
For a polarized abelian variety in a complex realization,
\[
 D=\MT(A)=
 \bigcap_{n\geq 1}\ \bigcap_{t\in\Hdg(W_n)} \Stab_{\GL(V)}(t).
\]
A finite list suffices.
\end{lemma}

\begin{proof}
The Mumford--Tate group is the smallest rational algebraic subgroup
through which the Hodge morphism factors over $\R$. It is connected
reductive, contains the scalars by the weight, and the indicated Hodge
tensors are exactly its invariants \cite[\S2.1, especially Lemma~2.1.7]{Moonen}.
We include the argument that the balanced tensors detect the group.

Let $P_n$ be the homogeneous polynomials of degree $n$ on $\End(V)$,
with action $(x f)(y)=f(yx)$. Let $I_n$ be those vanishing on $D$.
Right translation by $D$ preserves $I_n$, so reductivity gives a
$D$-equivariant rational projector $P_n\to I_n\subseteq P_n$.
As a $\GL(V)$-module, $P_n$ is a direct summand of finitely many copies
of $V^{\otimes n}$. Indeed linear functions on matrices are copies of
the standard representation indexed by rows, and symmetrization splits
the symmetric power. Extend the projector by zero on the complement.
Its matrix blocks belong to $\Hdg(W_n)$.

Consequently an element $x$ fixing all the indicated tensors preserves
every $I_n$ after extension of scalars. For $f\in I_n$, evaluation of
$x f$ at the identity gives $f(x)=0$. The ideal on matrices vanishing
on $D$ is homogeneous since $D$ contains all nonzero scalars. Its zero
set intersects $\GL(V)$ exactly in $D$, proving the reverse inclusion.
Noetherianity of the coordinate ring of $\GL(V)$ gives finiteness.
\end{proof}

Keeping just $V$ in the matrices loses no Tate coordinate. The group
$D$ is in $\GSp(V,\psi)$ by \eqref{eq:polar}, and the joint action on
$V$ and $\Q(1)$ is the graph of $\nu$. The same holds for $G_\ell$ by
the Weil pairing. The graph statement is rational and remains valid
at primes dividing the degree of the polarization.

\subsection{The search and its proof}\label{sec:search}

In this subsection $K$ is a number field. The comparison we use is
the following literature theorem, in the homological normalization of
its statement.

\begin{theorem}[{\cite[Theorem~1.1]{MT}}]\label{thm:mt}
For an abelian variety over a number field in $\C$, in Betti coordinates
one has $G_\ell^\circ=\MT(A)_{\Q_\ell}$ for every prime $\ell$.
\end{theorem}

The three computational assertions below separate finding equations,
certifying dimension and recovering the finite quotient.

\begin{proposition}\label[proposition]{prop:tensors}
One can enumerate the pairs $(n,t)$ with $t\in\Hdg(W_n)$, each with
a finite geometric construction over $\overline K$. For any finite
list, one can give a finite Galois extension $L/K$ and compute rational
tensors $t^\sigma$ for $\sigma\in\Gal(L/K)$ such that
\[
   \rho_\ell(\tau)\cdot t_\ell=(t^{\tau|_L})_\ell
       \quad(\tau\in\GK K,\ \ell\text{ any prime}).
\]
Here the subscript on a tensor means extension via Betti comparison.
\end{proposition}

\begin{proposition}\label[proposition]{prop:degrees}
For every $r\geq2$ the integer $b_r=\log_2[K_{r+1}:K_r]$ is computable
and at most $\dim G_2$. Equality holds for every sufficiently large $r$.
\end{proposition}

\begin{proposition}\label[proposition]{prop:cosets}
Given a finite list from \cref{prop:tensors} whose pointwise stabilizer
is $D$, one can compute $M$, all its components, the field and map in
\cref{thm:main}\textup{(iii)}, and the joint group with a finite quotient.
\end{proposition}

\begin{proof}[Number-field algorithm assuming the three propositions]
Start with the empty list. At round $j=1,2,\ldots$ inspect the $j$th
candidate construction in an exhaustive ordering, appending its
tensor if valid. Compute the dimension $u_j$ of the pointwise stabilizer
$S_j$ of the list by taking generators of the radical of its defining
ideal and linearizing those generators at the identity. This works
because the reduced group is smooth in characteristic zero.
Compute $b_{j+1}$ and stop this first loop when $u_j=b_{j+1}$.
Equivalently one may interleave the two computations by time steps,
keeping the smallest upper and largest lower bound seen.

Indeed $D\subseteq S_j$, and \cref{thm:mt,prop:degrees} give
\eqref{eq:bounds}. By \cref{lem:balanced,prop:tensors}, eventually
$S_j=D$, so the loop terminates. At the stopping round $D\subseteq
S_j^\circ$ and the dimensions are equal. Connectedness gives equality.
Compute $S_j^\circ$ and keep it as $D$.

Now test $S_j=D$ by equality of radical ideals. If the test fails,
extend the list, repeating the test after each addition.
The same finite-list argument guarantees termination. Apply
\cref{prop:cosets} and then the compact construction of
\cref{prop:compact}. This proves \cref{thm:main} over number fields.
\end{proof}

There is no test here for stabilization over a chosen number of rounds.
For example, over an algebraic closure a nonscalar operator $J$ with
eigenvalues $i,-i$ on a plane has a torus as its centralizer. Fixing
$J\otimes J$ permits precisely $J\mapsto\pm J$, giving the full
normalizer of that torus. Both stabilizers have dimension two.

%% file: sections/tensors.tex
\section{Enumerating tensors with their conjugates}\label{sec:tensors}

The input to \cref{prop:tensors} contains no period matrix. We use an
enumeration of algebraic data with a computable rational value. The
two requirements on such an enumeration pull in different directions.
Algebraic cycles are easy to enumerate, but their sufficiency for
arbitrary Hodge classes is open. Andr\'e's additional operation of
Lefschetz inversion ensures completeness and can be implemented on
rational cohomology.

\subsection{Effective Betti operations}\label{sec:betti}

We use real closed field quantifier elimination with real algebraic
coefficients, and compatible semialgebraic triangulation
\cite[Theorems~1.9 and 3.12]{Coste}. Here and below algebraic real
numbers can be encoded by polynomials and rational isolating intervals.
A useful effectivity observation is that for a compact semialgebraic
set and finitely many distinguished semialgebraic subsets one may
enumerate finite complexes and formulas for a triangulating map.
Continuity, bijectivity and the required unions of open simplices
are first-order conditions. For a fixed formula any real parameters
can be quantified. If suitable real parameters exist then real algebraic
parameters suffice, by the real closed field transfer principle.
Consequently this search terminates. A closed distinguished subset is
a subcomplex in such a triangulation.

\begin{lemma}\label[lemma]{lem:betti}
For smooth projective varieties over $\Qbar$ in a fixed complex
embedding, one can compute rational Betti homology and cohomology with
bases, cup products, fundamental classes, and the maps on homology
and cohomology of a specified morphism. In particular one can compute
pushforwards in cohomology and the K\"unneth projections for powers.
\end{lemma}

\begin{proof}
Embed projective space as rank-one Hermitian projectors by
$[z]\mapsto zz^*/(z^*z)$. This makes the complex points compact
semialgebraic sets, as in the proof of \cite[Proposition~7.8]{PTvL}.
Finite simplicial chains and cochains give the groups and the usual
ordered-simplex formula computes the cup product.

We explain how to use independent triangulations, a point also needed for
conjugate constructions. For a continuous semialgebraic map between
compact triangulated spaces, try successive barycentric subdivisions
of the source and vertex maps to the target. For each source vertex
require that the image of its open star lie in the open star of the
chosen target vertex. This is a finite list of decidable conditions.
The inverse images of the target stars form an open cover. By compactness
the source stars eventually refine it. For each simplex the chosen
vertices then lie in a common target simplex, and straight-line homotopy
there gives a simplicial approximation. The subdivision chain map
accounts for the change of source. This works also for the identity
between two triangulations.

On each connected component of complex dimension $d$, the fundamental
class has an integral generator determined up to sign by the top
simplicial boundary matrix. To choose the complex orientation, take an
interior point of a top simplex where the triangulating map in local
complex coordinates is differentiable with nonsingular real Jacobian.
Such points exist. On an open piece the semialgebraic map is smooth,
and the image of an open subset of the simplex is open in the manifold,
so the derivative must have full rank somewhere on that piece.
One can use a projection onto $d$ complex coordinates that is a chart
by the Jacobian criterion. Differentiability and the sign of the real
determinant are first-order tests using the definition of derivative.
Search over such projections and real algebraic points. The resulting
local sign fixes the generator. In dimension zero use the positive
point class.

The homology map and Poincar\'e duality now give the cohomological
pushforward. Products of pullbacks of basis elements under the
projections give the K\"unneth basis, and ordinary change of basis
gives the projections. All these matrices are rational.
\end{proof}

\subsection{Geometric constructions}

Use the isomorphism in \eqref{eq:polar} on the $n$ covariant factors of
$W_n$. After ordering tensor factors this yields
\begin{equation}\label{eq:kun}
   W_n \simeq H^1(A,\Q)^{\otimes 2n}(n)
     \ \subseteq\ H^{2n}(A^{2n},\Q(n)).
\end{equation}
The summand has degree one on every factor. Write $X=A^{2n}$.
All the identifications in \eqref{eq:kun} and the projection onto the
summand are Hodge maps, and are Galois equivariant in \'etale
realizations. Although we use the polarization to change coordinates,
the $\GL(V)$-equations are always imposed back in $W_n$.

We use Andr\'e's theorem \cite[Theorem~0.6.2 and \S6.3]{Andre} in the
following form. On a power of an abelian variety over the algebraically
closed field $\overline K\subset\C$, rational Hodge classes are motivated
over $\overline K$. For the algebraically closed base formulation see
also \cite[Theorem~2.4]{FFZ}, applied to the motive of the power and
its Tate twists. Indeed equality of the motivic and Mumford--Tate
groups there identifies maps from the unit object with the rational
Hodge vectors. Only this assertion for abelian varieties is needed.

In the definition of motivated classes \cite[\S3.1]{Moonen}, one allows
finite rational sums of classes
\begin{equation}\label{eq:motivated}
 (\pr_X)_*(\alpha\smile *_L\beta),\qquad
 L=\pr_X^*L_X+\pr_Y^*L_Y ,
\end{equation}
where $Y$ is smooth projective, $L_X,L_Y$ are ample classes and
$\alpha,\beta$ are rational algebraic cycle classes on $X\times Y$.
All data here are over $\overline K$. We take homogeneous pieces
and record the twists, retaining the part in degree $2n$ with twist
$n$ on $X$. One may separate components of $Y$ throughout.

Here is the computation of each ingredient.
\begin{enumerate}
\item Enumerate smooth projective $Y$ by homogeneous equations. For
ample classes enumerate projective embeddings and divide hyperplane
classes by positive integers. One may enumerate projective models
together with mutually inverse maps to verify an embedding onto its
image. A smooth hyperplane section can be found by testing hyperplanes
over $\Qbar$ for transversality. Its fundamental class gives the
hyperplane class. On a point the class is zero.
\item On $Z=X\times Y$, enumerate maps $f:T\to Z$ with $T$ smooth
projective of pure dimension and use $f_*1$, allowing rational linear
combinations. These are algebraic cycle classes by proper pushforward.
Every integral subvariety of $Z$ admits a smooth projective resolution
in characteristic zero, for example by embedded resolution
\cite[Theorem~1.0.2]{Wlo}. Its fundamental class pushes forward to the
class of the subvariety with multiplicity one. Thus the enumeration
covers all rational cycle classes. The algorithm only checks smoothness,
dimension and the given maps. It need not recognize which maps are
resolutions.
\item Put $d=\dim Z$ for a connected component. Write $L$ also for
cup product and compute the primitive subspaces
$P^a=\ker(L^{d-a+1}|_{H^a})$ for $0\leq a\leq d$.
Hard Lefschetz gives the unique decomposition into summands $L^j u$
with $u\in P^a$ and $0\leq j\leq d-a$. On these summands set
\[
                  *_L(L^j u)= L^{d-a-j}u .
\]
This is rational linear algebra by \cref{lem:betti}. With twists, a
class of degree $2b$ and twist $b$ goes to degree $2(d-b)$ and
twist $d-b$. In particular if $\alpha$ has codimension $c$ and
$\beta$ codimension $b$, the output in \eqref{eq:motivated} has
codimension $c+d-b-\dim Y$.
\end{enumerate}

\begin{proof}[Proof of \cref{prop:tensors}]
Fix the original Betti basis on $A$ once. Enumerate finite descriptions
as above for all $n$, ordered by length and then lexicographically,
with invalid descriptions discarded. The tests on projective equations,
morphisms and ample representatives are finite, and the cohomological
evaluations terminate. Project \eqref{eq:motivated} to the summand
\eqref{eq:kun} and pull back to $W_n$. All outputs are Hodge vectors
because the operations preserve Hodge type with their specified twists.
Conversely a Hodge tensor gives a Hodge class in the ambient power by
\eqref{eq:kun}. Andr\'e's theorem supplies a description in the enumeration,
and projection recovers the tensor.

Retain the algebraic data for every expression. For a finite list take a
normal closure $L$ over $K$ of the field of these data, including those
for the ample classes. For each $\sigma\in\Gal(L/K)$ apply $\sigma$
to the defining data and evaluate the resulting construction anew.
The powers of $A$ are unchanged, so their fixed Betti bases give a
rational output $t^\sigma$ in the same space. The auxiliary
triangulations are internal to each evaluation.

To verify this rule, use Betti--\'etale comparison with Tate twists
\cite[Corollary~17.8(b), \S19 and Theorem~21.1]{LEC} and its
compatibility with motivated classes
\cite[Proposition~2.3 and \S2.4]{Andre}. Cycle classes, pullback, cup product and the trace
maps defining Poincar\'e duality commute with comparison. For the
pushforwards used here one can equivalently use adjunction to pullback
under the two trace pairings. Trace normalization is determined by
the class of a point. The primitive decomposition is characterized by
kernels and direct sums of powers of cup product, so conjugation carries
$*_L$ to the operator for the conjugate ample class. These identities,
followed by \eqref{eq:kun}, give precisely the action of any lift of
$\sigma$ in every $\ell$-adic realization. In particular the rule is
independent of the chosen description, by injectivity of scalar
extension. There is no action on Betti coordinates obtained by applying
$\sigma$ to their rational entries.
\end{proof}

The use of smooth sources in the enumeration does not turn the output
into an algebraic cycle on $X$. The auxiliary Lefschetz involution is
computed on cohomology and need not be furnished by a known algebraic
correspondence.

%% file: sections/torsion.tex
\section{Dimension from division fields}\label{sec:torsion}

For a compact $\ell$-adic matrix group, the size of the image at one
finite level can reflect several different phenomena, including its
component group. We use the kernel from one level to the preceding
one. At $2$ the calculation starts at level $4$.

\begin{lemma}\label[lemma]{lem:log}
Let $\Gamma\subseteq\GL_N(\Z_2)$ be a closed subgroup with Zariski
closure $G$ over $\Q_2$. For $r\geq2$ put
$\Gamma_r=\Gamma\cap(1+2^r\Mat_N(\Z_2))$. Then
\[
    B_r=\{2^{-r}(\gamma-1)\bmod 2:\gamma\in\Gamma_r\}
       \subseteq\Mat_N(\F_2)
\]
is a vector space of dimension at most $\dim G$. If $\Gamma$ is
open in $G(\Q_2)$, this dimension equals $\dim G$ for all sufficiently
large $r$.
\end{lemma}

\begin{proof}
Multiplication induces addition and the kernel of the displayed map
is $\Gamma_{r+1}$. For $\gamma\in\Gamma_r$ the matrix logarithm satisfies
\[
   2^{-r}\log\gamma\equiv 2^{-r}(\gamma-1)\pmod{2}.
\]
Indeed for $j\geq2$ the valuation of the $j$th term after division
by $2^r$ is at least $(j-1)r-v_2(j)\geq1$.
The curve $\exp(t\log\gamma)$ for $t\in\Z_2$ lies in $G(\Q_2)$.
It does so for nonnegative integers, which are dense, and polynomial
equations are continuous. Differentiating at zero gives
$\log\gamma\in\Lie G$.

The lattice $\Lambda=\Lie G\cap\Mat_N(\Z_2)$ has rank $\dim G$ and
is saturated, so $\Lambda/2\Lambda$ injects into $\Mat_N(\F_2)$.
It contains $B_r$ in this identification, proving the bound.

Conversely, for $X\in\Lambda$ consider $\exp(tX)$ for $t$ sufficiently
small. It lies in $G(\Q_2)$. To see this directly, the derivation of
regular functions on $\GL_N$ given by the vector field $y\mapsto yX$
preserves the ideal of $G$, by translation of the tangent space.
Thus every Taylor coefficient of $f(\exp(tX))$ vanishes for each
defining equation $f$ of $G$. The power series converge near zero.
By openness, for a fixed basis $X_1,\ldots,X_e$ of $\Lambda$, all
$\exp(2^r X_i)$ lie in $\Gamma_r$ once $r$ is sufficiently large.
Their images in $B_r$ are $X_i\bmod2$, by the exponential series and
$v_2(j!)\leq j-1$. They span the required space.
\end{proof}

\begin{proof}[Proof of \cref{prop:degrees}]
Apply \cref{lem:log} to the image of $\rho_2$ on $T_2 A$, with
$N=2g$. This image is compact. Bogomolov's theorem
\cite[\S2, Theorem~3 and the discussion of openness]{Bog} gives
algebraicity of the Lie algebra of the Tate module image.
Equivalently the image is open in the points of its Zariski closure,
as recalled in \cite[Remark~4.2.3]{Moonen} and \cite[p.~1]{Zopen}.
We use this result over a number field at the fixed prime $2$. We have
\[
  \Gal(K_{r+1}/K_r)\simeq\Gamma_r/\Gamma_{r+1}\simeq (B_r,+).
\]
Both fields can be computed by forming the finite \'etale kernels of
multiplication by $2^r$ and $2^{r+1}$ using the group law.
One solves their zero-dimensional equations on projective charts
and adjoins all point coordinates in normalized charts. The towers
can be formed inside one splitting field, or one can just take the ratio
of their absolute degrees. The lemma gives the result.
\end{proof}

The proof never uses an effective bound on the open neighborhood
contained in the image. It also works without selecting any integral
symplectic basis. This is useful when the polarization is not principal.

%% file: sections/components.tex
\section{Arithmetic components and finite quotients}\label{sec:components}

The algebraic principle in this section is the description by finite
tensor actions in \cite[Theorem~2.2.2]{GGL}, in the rational form of
the proof of \cite[Theorem~9.8]{VII}. We spell out its effective version
because the list produced by our stopping test need not be closed under
Galois conjugation.

\begin{proof}[Proof of \cref{prop:cosets}]
Let $t_1,\ldots,t_m$ be the final list and take $L/K$ as in
\cref{prop:tensors}. For every $\sigma\in\Gal(L/K)$ form the rational
algebraic set
\begin{equation}\label{eq:cosets}
   C_\sigma=\{x\in\GL(V):x\cdot t_i=t_i^\sigma
                  \text{ for }1\leq i\leq m\}.
\end{equation}
The right sides are known rational vectors, not elements of an
unspecified period field. Given $\ell$, choose a lift $\tau\in\GK K$
of $\sigma$ for the proof. By \cref{prop:tensors} and the second
stopping test we have the equality of algebraic sets
\[
          (C_\sigma)_{\Q_\ell}
               =\rho_\ell(\tau)D_{\Q_\ell}.
\]
Indeed left multiplication by $\rho_\ell(\tau)^{-1}$ converts the
equations to the pointwise stabilizer equations. The translated locus
is $D_{\Q_\ell}=G_\ell^\circ$ by \cref{thm:mt}. Translating back gives
one geometric component of $G_\ell$.

The union $M=\bigcup_\sigma C_\sigma$ is thus contained in $G_\ell$
after base change and contains its dense Galois image. This proves
equality for every $\ell$. The group laws and the component products
$C_\sigma C_{\sigma'}=C_{\sigma\sigma'}$ follow by the same comparison
and descent. Repeated components can be merged by testing equality
of the tuples on the right of \eqref{eq:cosets}. In particular the
subgroup
\begin{equation}\label{eq:kernel}
 N_L=\{\sigma\in\Gal(L/K):t_i^\sigma=t_i\text{ for all }i\}
\end{equation}
is normal and the component map is precisely restriction to $L$
followed by reduction modulo $N_L$. Return $L^{N_L}$, computed by
linear fixed-space equations and a primitive element. The comparison
uses a lift only to prove correctness. The algorithm never computes
an infinite Galois matrix.

For any finite extension $F/K$, the closure of $\rho_\ell(\GK F)$
contains $G_\ell^\circ$. In fact it is a closed subgroup of finite
index since finitely many translates cover $G_\ell$. It is connected
exactly when its projection to the component group is trivial,
equivalently $F\supseteq L^{N_L}$. Even for an infinite algebraic
extension, connectedness forces the same containment by projection to
the finite group. We make no converse assertion for infinite extensions.

Finally, given $E/K$ with group $\Delta$, identify $\Delta$ with its
left regular permutation matrices. In the product of the two matrix
groups output
\begin{equation}\label{eq:joint}
     M_E=\bigcup_{\sigma\in\Gal(LE/K)}
             C_{\sigma|_L}\times\{\sigma|_E\}.
\end{equation}
The identity component of the joint closure is
$D_{\Q_\ell}\times\{1\}$, by the finite-index argument applied to
$\GK E$. Each displayed translate meets the joint image, and the
union contains that image. Thus the same proof computes the joint
closure. This keeps all dependencies between the two coordinates.
\end{proof}

Here and in the sequel one may also label the image by a homomorphism
to a finite group that fails to be onto. Use its image as quotient
and retain the given embedding in the target. This convention is
useful at split fibers.

\begin{corollary}\label[corollary]{cor:intersection}
Over a number field one can compute the field
$\bigcap_{\ell} K(A[\ell^\infty])$, where the intersection runs over
all primes.
\end{corollary}
\begin{proof}
Apply Larsen and Pink \cite[Theorem~0.1]{LP} to the compatible system
on $H^1$ with the set of all primes. Dualization changes neither the
kernels nor connectedness. Their intersection is $\kconn K$, as
also recorded in \cite[(1.1)]{GL}.
\end{proof}

%% file: sections/compact.tex
\section{Exact equations for the compact group}\label{sec:compact}

Put $H=\ker(\nu:M\to\Gm)$, in rational symplectic coordinates with
matrix $\Omega=\left(\begin{smallmatrix}0&I_g\\-I_g&0\end{smallmatrix}\right)$.
A compact group can be obtained by intersecting with a unitary group
once the Hermitian form is chosen correctly. The original Hodge metric
provides an existence proof. We show that a substitute can be found
using just $H$ and $\Omega$.

\begin{proposition}\label[proposition]{prop:compact}
Suppose $M\subseteq\GSp(V,\psi)$ is given by rational equations and
$M^\circ=\MT(A)$ in a Betti marking. One can find a real algebraic
symplectic change of basis in which
\[
                    U=H(\C)\cap\mathrm U(2g)
\]
is maximal compact in $H(\C)$. In these coordinates $U$ is Zariski
dense in $H_\C$, and its connected components correspond to those
of $M_\C$. The resulting subgroup of $\USp(2g)$ is unique up to
conjugacy in $\USp(2g)$.
\end{proposition}

\begin{proof}
First, $H_\C\cap D_\C$ is connected. The complex Hodge cocharacter
$\mu:\Gm\to D_\C$, inverted if necessary, satisfies
$\nu\mu(z)=z$ by its action on $\Q(1)$. The morphism
$x\mapsto x\mu(\nu(x))^{-1}$ maps $D_\C$ onto the intersection.
The same section shows that each component of $M_\C$ meets $H_\C$ in
one translate of this connected kernel. This step uses the Hodge
cocharacter. The scalar map by itself has multiplier $z^2$.

\paragraph{Finding a metric.}
Search over the real algebraic numbers for a matrix $J$ satisfying
\begin{equation}\label{eq:metric}
   J\in H(\R),\qquad J^2=-I,\qquad
   P=\Omega J=P^{\mathsf T}>0 .
\end{equation}
Here positivity means positive definite. These are semialgebraic
conditions. The complex structure of the polarized torus gives a real
solution. Indeed the value of the Hodge morphism at $i$, or its
negative, is that complex structure, belongs to $D(\R)$, and has
multiplier one. The Riemann bilinear relations give the required sign
of positivity. Thus real closed field transfer and search give a
solution with algebraic entries. We do not need this solution to
define the original Hodge filtration.

For $x\in H(\C)$ the adjoint with respect to the Hermitian metric
of matrix $P$ satisfies
\[
        P^{-1}x^*P=J^{-1}\overline{x}^{\,-1}J\in H(\C),
\]
because $H$ is real and symplectic. In the real metric $P$ the
operator $J$ is orthogonal. Choose a unit vector $e$, then $Je$, and
continue in the orthogonal complement of the pair, which is
$J$-stable. The identities $\psi(e,Je)=1$ and
$\psi(x,y)=-x^{\mathsf T}PJy$ show that the resulting basis, ordered
as $e_1,\ldots,e_g,Je_1,\ldots,Je_g$, is symplectic. All steps use
real algebraic numbers. In this basis $H(\C)$ is closed under the
ordinary adjoint.

\paragraph{Polar decomposition.}
Write $H'$ for the group in the new coordinates. For a positive
Hermitian $a\in H'(\C)$ all complex powers $a^z$ defined via the real
logarithms of its positive eigenvalues lie in $H'(\C)$. Indeed in
diagonal coordinates a defining equation at $a^z$ becomes a sum
$\sum_j c_j b_j^z$ with distinct $b_j>0$ after grouping terms.
It vanishes at all nonnegative integers. A Vandermonde matrix forces
all $c_j$ to vanish. In particular
\[
  x=u a,\qquad a=(x^*x)^{1/2},\qquad u=x a^{-1}\in U
       \quad (x\in H'(\C)).
\]
The path $u a^t$ gives a deformation retraction onto $U$. Complex
algebraic group components are connected in the analytic topology,
so the assertion on components follows. Moreover $a^{it}\in U$ for
real $t$. Analytic continuation of each regular function vanishing on
$U$, along $z\mapsto u a^z$, gives Zariski density.

If a compact subgroup contains $U$, it contains the positive factor
of each of its elements. All positive and negative integral powers
of that factor are bounded, forcing it to be the identity. This proves
maximality.

\paragraph{Conjugacy.}
For completeness, let $C$ be any compact subgroup of $H'(\C)$. Set
$R=\int_C cc^*\,dc$ for Haar probability. On the set of positive
Hermitian $a\in H'(\C)$ minimize $\tr(Ra)$. A minimum exists since
$R>0$ bounds the eigenvalues of $a$ from above on sublevel sets and
$\det a=1$ then bounds them away from zero. It is unique. Between
two distinct such matrices $a,b$ the curve
\[
        a^{1/2}(a^{-1/2}ba^{-1/2})^t a^{1/2},\qquad 0\leq t\leq1 ,
\]
lies in the same set, and the objective along it is a positive linear
combination of exponentials of real linear functions, at least one
nonconstant. It is strictly convex. Since $cRc^*=R$, the unique
minimizer satisfies $c^*ac=a$ for every $c\in C$. Thus $a^{1/2}$
conjugates $C$ into $U$. This argument also applies to disconnected
groups. Moreover the conjugator $a^{1/2}$ lies in the identity
component by the path of real powers, so conjugating in this way
respects the component labels.

Any two resulting maximal compact groups are therefore conjugate
by a complex symplectic matrix $s$, allowing also for the initial
symplectic changes of coordinates. As both groups are unitary,
$s^*s$ commutes with the source group. Its positive square root
is symplectic by the power argument in $\Sp_{2g}(\C)$. The unitary
factor of $s$ is then a symplectic conjugator as well.
\end{proof}

The output equations are the real and imaginary parts of the
transformed equations of $H$ together with $x^*x=I$.
Inverse coordinates can be eliminated by $x^{-1}=x^*$ on this locus.
The same operation on each component gives its label. All the
coefficient fields are explicit. Changes of complex embedding of
the input give the same compact answer up to the stated conjugacy.
Indeed comparison at one prime identifies the two full groups over
$\overline{\Q}_\ell$ via the common Tate module, with the forms agreeing
up to a scalar. Rescaling the conjugator makes it symplectic.
The equations for such a conjugator thus have a solution over $\C$,
and the last part of the proof applies.

%% file: sections/families.tex
\section{Finitely generated fields}\label{sec:families}

Let $K$ have positive transcendence degree over $\Q$ and let $k$ be the
algebraic closure of $\Q$ in $K$. We use an abelian scheme over a
smooth geometrically integral $k$-variety $S$ with function field $K$.
Include a finite Galois extension $E/K$ with group $\Delta$, possibly
trivial. For a closed point $s$ write $k(s)$ for its residue field.

\begin{proposition}[Two closed fibers]\label[proposition]{prop:two}
After spreading out $A$ and $E$, choose closed points $s_1,s_2$ of $S$
such that $k(s_1)\otimes_k k(s_2)$ is a field. In a common marking let
$B$ be the Zariski closure of geometric monodromy, and $M_i$ the full
arithmetic groups of the fibers, all including the finite permutation
coordinate. The joint arithmetic group over $K$ at every prime is obtained
by scalar extension from
\begin{equation}\label{eq:product}
                  M_E=\overline{B M_1 M_2}^{\,\Zar}.
\end{equation}
The model, points, marking and right hand side are computable.
\end{proposition}

A fiber can acquire additional Hodge classes upon specialization.
The formula uses the images of the two decomposition groups in
$\GK k$. There is no hypothesis on the Hodge classes of either fiber.

\subsection{An effective model and the choice of points}

The constant field $k$ is finite over $\Q$, since degrees of its
finite subextensions are bounded by the degree of $K$ over a purely
transcendental subfield over $\Q$ of full transcendence degree. Search
over number fields $k'$ embedded in $K$ and smooth geometrically
integral affine $k'$-varieties with a specified isomorphism of function
fields to $K$. Test the two compositions on field generators. Absolute
irreducibility and smoothness are algebraic tests. Geometric integrality
ensures $k'$ is algebraically closed in the function field, so a success
identifies $k$. A smooth open of a model over the actual constant field
ensures existence.

After clearing denominators shrink the model to extend the projective
variety, its maps and polarization, and to realize $E$ by a finite
\'etale right $\Delta$-torsor $T\to S$. These operations can be done by
search over principal open sets. One can certify relative smoothness
of dimension $g$ on affine charts by local defining equations with
invertible Jacobian minors of the required codimension, checking
generation of the ideal there. Projectivity gives properness. The group
identities can be tested on charts as in \cref{sec:data}. Geometric
connectedness of fibers is locally constant for a smooth proper
family, and holds at the generic point.

We can use the original projective embedding throughout the fiber
computations. If a different polarization was specified, extend its
very ample presentation over a finite \'etale cover after shrinking.
The class divided by its scale is flat on that cover and invariant
under the deck action on a normal closure. Indeed its conjugates agree
on the geometric generic fiber, hence everywhere by smooth proper
base change. For both this assertion and connectedness one can work
over the algebraic closure of the constants and apply proper smooth
base change with finite coefficients in degrees two and zero,
respectively \cite[Theorems~20.2 and 20.4]{LEC}, passing to the limit
for the polarization. We obtain the required rational form at the
marking by using any lift. For $T$, extend a multiplication table in a
$K$-basis of $E$, invert its discriminant, and extend the deck maps,
checking the torsor isomorphism $T\times\Delta\simeq T\times_S T$.
All these requirements hold on some common open. No extension of
the constant field is made in the arithmetic problem.

\begin{lemma}\label[lemma]{lem:points}
One can find the pair in \cref{prop:two}. More generally, given a
connected finite \'etale cover $Y\to S$, one can find a closed point
of $S$ where its fiber is the spectrum of a field.
\end{lemma}

\begin{proof}
For the second assertion, on a nonempty open use a finite \'etale
surjection to an open $W\subseteq\mathbb A_k^{\dim S}$, obtained by
Noether normalization and generic \'etaleness. The composite from the
corresponding open of $Y$ is connected. By Hilbert irreducibility
\cite[Proposition~3.3.5 and Theorem~3.4.1]{Serre} some $k$-point of
$W$ has field fiber in this composite. Indeed one can use a primitive
polynomial for the composite function field after further shrinking.
Its irreducibility over $k(W)$ suffices, even in the presence of a
constant extension. The intermediate finite \'etale fiber algebra
injects into that field and so is itself a field. This gives the desired
point of $S$. Compare the Hilbert argument of
\cite[proof of Lemma~6.1]{GoelM}.

For the pair choose any closed point $s_1$. Let $k'_1$ be the normal
closure of $k(s_1)/k$. The cover $S\times_k k'_1\to S$ is connected
by geometric integrality. The second assertion supplies $s_2$ with
$k'_1\otimes_k k(s_2)$ a field, which implies the required condition.
All searches can enumerate algebraic points and take the fields
generated by their coordinates. Finite \'etale algebras over number
fields are tested for being fields by factorization. We may avoid
finitely many points by shrinking.
\end{proof}

\subsection{Transport in a common marking}\label{sec:marking}

Choose an embedding $k\subset\C$ and complex points above the two
closed points extending this embedding. Use the first as base point
$b$. Compute generators of the topological fundamental group of
$S(\C)$ and a path from the second point to $b$. To do so take the
closure in projective space and triangulate compatibly with the
boundary and the two points. The boundary is a subcomplex. In the
barycentric subdivision take the full subcomplex on the barycenters
of faces outside the boundary subcomplex. On each subdivided simplex
in the complement renormalize the sum of the retained coordinates
to one and set the remaining coordinates to zero. The retained sum
is positive there, and straight interpolation gives a deformation
retraction compatible on faces. A spanning tree of the finite
one-skeleton and the remaining edges give the required paths and
generating loops. All paths so obtained are semialgebraic over real
algebraic numbers.

For any one of these paths $\gamma:[0,1]\to S(\C)$ form the topological
pullback $\mathcal A_\gamma$ of the family. It is compact semialgebraic
with distinguished endpoint fibers. Smooth proper local triviality
over the base \cite[\S20]{LEC} implies that the inclusions $i_j$ of the endpoint fibers
are homotopy equivalences, since the interval is contractible. Thus
homology transport is
\begin{equation}\label{eq:path}
  H_1(\mathcal A_{\gamma(0)},\Q)
     \xrightarrow{(i_0)_*} H_1(\mathcal A_\gamma,\Q)
     \xrightarrow{(i_1)_*^{-1}} H_1(\mathcal A_{\gamma(1)},\Q).
\end{equation}
This follows by trivializing the pulled-back bundle. The computation
only needs the two inclusions, by compatible triangulation and
the change of basis procedure of \cref{lem:betti}. This is the
homological version of the interval computation in
\cite[proof of Lemma~4.2, pp.~16--17]{GoelP}.

For the finite cover use $H_0$ in \eqref{eq:path}, with its point
basis. Choose one lift of $b$ to $T$ and identify all the lifts with
$\Delta$ by the right action. Transport commutes with that action,
so at the base point permutations are left translations. This
construction keeps the full finite set even when $T_{s_i}$ has
several field factors. Compute its arithmetic action by splitting
its finite \'etale algebra over $k(s_i)$ and permuting all its
geometric points. Form the joint group with the abelian fiber by
\eqref{eq:joint}, using the splitting field and its permutation
representation. Transport both coordinates to $b$. This yields the
groups $M_1,M_2$ over $\Q$.

The loop matrices in the two coordinates are rational. Apply the
algorithm of Derksen, Jeandel and Koiran \cite[Theorem~9]{DJK}
to compute the Zariski closure $B$ of the group they generate.
For the comparison with a generic fiber, an embedding $K\hookrightarrow\C$
extending that of $k$ gives a complex point of $S$. A path to $b$
identifies its Betti space with our marking. This identifies the
rational vector spaces and the polarization. Parallel transport need
not identify the Hodge filtrations. In this marking $\MT(A)$ always
refers to the transported group of the generic fiber, which may be
larger than the Mumford--Tate group of the fiber at $b$. The algorithm
uses the closed-fiber coordinates without computing that last path. Changing this
path conjugates the representation by geometric monodromy. The group
is unchanged, but the component labels may be conjugated. Fix one path
for all primes. Transporting the chosen lift of $b$ back along it
specifies the embedding $E\hookrightarrow\overline K$ used for the
joint representation. A different lift conjugates the finite coordinate
by an element of $\Delta$. For simultaneous labels one can choose a
single lift on the cover of a compositum and restrict it throughout.

\subsection{One multiplication map}

\begin{proof}[Proof of \cref{prop:two}]
Use the exact sequence and generic-point surjection
\[
  1\longrightarrow\Pi_{\mathrm{geom}}
   \longrightarrow\Pi=\pi_1^{\et}(S,b)
   \longrightarrow\GK k\longrightarrow1,\qquad
     \GK K\twoheadrightarrow\Pi ,
\]
where $\Pi_{\mathrm{geom}}=\pi_1^{\et}(S_{\bar k},b)$ and base points
are compared as above. The exact sequence applies by geometric
connectedness, and the surjection by normality and integrality
\cite[Tags 0BTX and 0BQI]{Stacks}. The representation factors
through $\Pi$ because all finite torsion schemes and $T$ are
finite \'etale over $S$. Under the comparison
$H_1(\mathcal A_s(\C),\Z)/\ell^a\simeq\mathcal A_s[\ell^a](\C)$,
path transport is compatible with the action on these covers.
For instance on a complex torus with lattice $\Lambda$ this map is
$v\mapsto v/\ell^a\bmod\Lambda$ and varies locally with the lattice.
Topological loops have dense image on the geometric side by Riemann
existence \cite[Remark~3.3(c) and Theorem~3.4]{LEC}. For density one only needs that a
connected finite \'etale cover over $\bar k$ stays connected on passage
to $\C$ and analytification.

Consequently the closure of the image of $\Pi_{\mathrm{geom}}$ is
$B_{\Q_\ell}$. Here the Zariski closure of a set of rational matrices
commutes with field extension. In each bounded degree its equations
are the kernel of linear conditions over $\Q$, of which finitely
many suffice. Let $P_i\subseteq\Pi$ be the image of $\GK{k(s_i)}$
at the chosen point transported to $b$. Its representation has
closure $(M_i)_{\Q_\ell}$ by the number-field calculation. Its
projection to $\GK k$ is $\GK{k(s_i)}$ under the chosen embedding,
since the paths are geometric and act trivially on constant covers.

Write $k_i=k(s_i)$. The condition on $k_1\otimes_k k_2$ says that
$\GK{k_1}$ acts transitively on $\Hom_k(k_2,\bar k)$, that is, on
$\GK k/\GK{k_2}$. Thus $\GK k=\GK{k_1}\GK{k_2}$ as a set product.
No normality of either subgroup is needed. Lifting the two factors
gives the set equality
\begin{equation}\label{eq:pi}
              \Pi=\Pi_{\mathrm{geom}}P_1P_2 .
\end{equation}
The three images are individually Zariski dense in their closures,
so their product as subsets of the Cartesian product is dense there
by successive specialization of variables. Applying multiplication
and taking the image closure proves \eqref{eq:product} over $\Q_\ell$.

Compute this image closure over $\Q$ by eliminating $y_0,y_1,y_2$
from the three sets of equations for $y_0\in B$, $y_i\in M_i$
and $x=y_0y_1y_2$, with inverse determinant coordinates understood.
The ideal of the image closure is the kernel of the induced map on
coordinate rings, and kernels commute with field extension. The same
elimination therefore works for all $\ell$. The point of
\eqref{eq:pi} is that no iteration of products or recognition of
generic specializations is needed.
\end{proof}

\subsection{Computing the field from a finite quotient}\label{sec:graph}

First apply \cref{prop:two} with the trivial quotient, and call the result
$M$. Its identity component is $\MT(A)$ in this marking, by
\cite[Corollary~6.1]{MT} applied to the $1$-motive $[0\to A]$.
Indeed transport identifies the comparison groups over $\Q_\ell$,
and equality of rational algebraic groups can be tested after that
extension. Thus \cref{prop:compact} applies.

One must still identify the quotient maps on individual Galois
elements. Following the graph argument of \cite[Proposition~5.1]{Barez},
we give a finite test that recognizes the desired extension. Let
$m=\#\pi_0(M)$, computable by absolute decomposition. For $m=1$ return
$K$. Otherwise keep $S$ and the two points fixed. Enumerate connected
finite \'etale Galois covers of $S$ of degree $m$, with their deck
actions. For each generic field $E$ so obtained compute $M_E$ by
\cref{prop:two}. Stop when
\begin{equation}\label{eq:count}
                         \#\pi_0(M_E)=m .
\end{equation}
Here are details ensuring that the same two abelian fibers suffice
for this entire search. Enumerate finite principal open covers of the
affine $S$ and, on each chart, algebras of rank $m$ specified by
a unit and multiplication table on a free module. Require associative,
commutative multiplication and invertible trace discriminant.
Give transition matrices on overlaps and check the algebra identities
and cocycle equations. Enumerate group tables of order $m$ and actions
compatible on overlaps, testing the torsor isomorphism on each chart.
Require the generic algebra to be a field. To test this, enumerate
elements until the characteristic polynomial of multiplication is
square-free, then test that polynomial for irreducibility. Such an
element exists since a finite \'etale algebra over the infinite field
$K$ has an element separating its geometric points, by avoidance of
finitely many proper linear subspaces.
All checks use finitely many ring operations, ideal tests and field
computations. Every required cover occurs since a finite \'etale
algebra is locally free as a module. For path transport the cover is
also effective as a single affine scheme. Indeed the base is affine,
and one can enumerate global sections as compatible tuples on the
charts until they span on each chart, by local module tests. Such
a list exists by finite generation over the affine base. Their
values give affine coordinates separating the points over every
base point and the local tables give their equations. One may now
reuse the two marked abelian fibers, adding each new finite coordinate
by \eqref{eq:joint}.

\begin{proof}[Correctness and termination of the field test]
Fix $\ell$ and let $\delta_\ell$ be the component map. It is
surjective, since an image dense over $\Q_\ell$ remains Zariski
dense over its algebraic closure and meets every open component.
For the density statement, expand the finitely many coefficients of
a vanishing polynomial in a basis of their $\Q_\ell$-span. The map
is continuous with finite target. The identity component of the joint
group is $M^\circ\times\{1\}$ by finite index, hence its components
are in bijection with the image of
\[
  (\delta_\ell,\mathrm{res}_E):\GK K\longrightarrow
       \pi_0(M_{\overline{\Q}_\ell})\times\Gal(E/K).
\]
Both projections are onto groups of order $m$. The test succeeds
precisely when this image is the graph of an isomorphism, equivalently
when the two kernels coincide. At $\ell=2$ the fixed field of
$\ker\delta_2$ is a finite Galois extension of degree $m$.
Since $\rho_2$ factors through $\Pi$, so does $\delta_2$.
Its kernel in $\Pi$ defines a connected finite \'etale Galois
cover of this very $S$. The enumeration therefore includes a
successful candidate. The test is on one rational group valid at every
prime. For a successful candidate, the projection $M_E\to M$ is
an isomorphism, as can be checked over $\overline{\Q}_2$ on the
disjoint translates of $M^\circ$. Its inverse followed by the second
projection is a morphism over $\Q$ to the constant group $\Delta$.
It identifies each component by its finite coordinate and induces
restriction at every prime. The finite-index argument of
\cref{prop:cosets} now proves minimality. This completes the proof of
\cref{thm:main}.
\end{proof}

\subsection{A single fiber certified at level four}\label{sec:one}

The two-fiber procedure avoids division fields over the function field.
For abelian varieties there is also a direct alternative. It uses the
classical level bound on the connectedness extension
\cite[Remark~3.1]{SZ}. We include the short argument at level four.

\begin{proposition}\label[proposition]{prop:one}
Let $E=K(A[4])$, enlarged by any requested finite Galois extension.
On a model carrying the $E$-torsor, choose one closed point $s$ at
which its fiber is a field. With the joint coordinate for $E$,
\[
               M_E=\overline{B M_s}^{\,\Zar},
\]
where $M_s$ denotes the transported arithmetic group of the fiber.
The component map from $\Gal(E/K)$ to $\pi_0(M)$ and the fixed field
of its kernel in $E$ can be computed from this product.
\end{proposition}

\begin{proof}
We give the argument at $2$ first. For each $n$, the subspace of
$W_n\otimes\Q_2$ fixed by $G_2^\circ$ is stable under $G_2$ with
finite action. Its intersection with
$\End_{\Z_2}((T_2 A)^{\otimes n})$ is a saturated lattice.
The subgroup $\GK E$ acts trivially modulo $4$ on the ambient lattice,
and hence also on the intersection by saturation. A finite-order
matrix that is the identity modulo $4$ on a free $\Z_2$-module is
the identity, by the matrix logarithm or \cite[Lemma~4.1]{PTvL}.
Thus $\GK E$ fixes these invariant spaces pointwise for all $n$.
By \cref{lem:balanced} and \cite[Corollary~6.1]{MT} it maps into
$G_2^\circ$.
The same containment holds at every prime by Serre's independence
theorem \cite[Theorem~2.11]{SZ}. This use of the classical result permits
running the one-fiber procedure on its own. At each $\ell$ the
kernel of the finite coordinate on the joint closure is therefore
precisely $G_\ell^\circ\times\{1\}$, by finite index.

We can compute $E$ by the finite torsion calculation of
\cref{sec:torsion} over the presented field. Choose $s$ by
\cref{lem:points}. Its decomposition group $P_s$ acts transitively on
the regular $\Delta$-set and hence surjects onto $\Delta$.
The subgroup $\Pi_{\mathrm{geom}}P_s$ is the inverse image of
$\GK{k(s)}$ in $\Pi$, so has finite index. Its image closure contains
the joint identity component and meets every joint component.
This proves the formula, using the same multiplication argument as
before. In particular the joint group has a rational model by this
formula, and projection recovers $M$ at all primes.
For each finite coordinate project its component to $M$ and
record the component hit. The kernel of this finite homomorphism fixes
$\kconn K$ in $E$. The group for any smaller requested quotient is
obtained by projection.
\end{proof}

%% file: sections/applications.tex
\section{Reading the output}\label{sec:applications}

The equations also describe the action on tensors that were never
encountered during the search. Let $W$ be a specified tensor
construction from $V$, its dual and the Tate line. To find $W^D$, reduce
the entries of $x\cdot w-w$ modulo the ideal of $D$, treating the
coordinates of $w$ as unknowns. Set the coefficients of the normal
forms equal to zero. The resulting rational linear system computes
the Hodge vectors, by the defining property of the Mumford--Tate group.
In \cref{sec:families} these are the generic Hodge vectors expressed
in the chosen marking.
The action of a component on this space can be evaluated at any
algebraic point of that component. It is independent of the point
since $D$ acts trivially, and rational since the component and the
representation are defined over $\Q$. Taking the fixed field of the
kernel of this action in $\kconn K$ determines the minimal field fixing
these tensors in every $\ell$-adic realization.

\subsection{Trace moments on components}

Write $U=\ST(A/K)$ in the coordinates of \cref{prop:compact}.
For $\delta\in\pi_0(M)$ write $U_\delta$ for its compact component,
with the translate of Haar probability on $U^\circ$. For $n\geq0$ the
algorithm computes the moment
\begin{equation}\label{eq:moment}
   m_n(\delta)=\int_{U_\delta}(\tr u)^n\,du
      =\tr\left(x_\delta\mid (V_\C^{\otimes n})^{H^\circ}\right),
      \qquad x_\delta\in H_\delta(\Qbar).
\end{equation}
Here $H_\delta$ is the corresponding component of the multiplier kernel
in the original rational coordinates. Indeed the $n$th power of the
trace is the trace of the tensor power. Averaging the latter operator
over $U^\circ$ projects onto its invariants, which equal the
$H^\circ$-invariants by density. Translation gives the trace on the
right. We can compute it by the same linear equations, now with
$H^\circ$ in place of $D$. It is rational and constant on conjugacy
classes of components. The total moment is the average over $\delta$.

\begin{corollary}\label[corollary]{cor:primes}
Suppose $K$ is a number field. For every $n\geq0$ and conjugacy class
$C$ in $\Gal(\kconn K/K)$, the limiting $n$th moment of the normalized
arithmetic Frobenius trace at good places with Frobenius in $C$,
ordered by norm, is computable. It is $m_n(\delta)$ for any
$\delta\in C$ under the computed identification.
\end{corollary}

\begin{proof}
Use the Sato--Tate theorem in \cite[Theorem~9.8]{VII} for the given
positive-dimensional polarized abelian variety over the number field.
Its rational monodromy group in Betti coordinates agrees with $M$
by comparison at one prime. At a good place $v$ of norm $q_v$, the
theorem gives equidistribution of the compact conjugacy classes of
semisimple arithmetic Frobenius divided by the positive $\sqrt{q_v}$.
The unipotent part lies in $M^\circ$ since its powers have connected
Zariski closure in characteristic zero. The normalizing scalar also
belongs to $M^\circ$, so the component is unchanged. Away from the finitely many ramified places, apply
equidistribution to the trace power times the indicator of $C$ and
to the indicator alone. The indicator is continuous on the compact
group and its integral is $|C|/|\pi_0(M)|>0$. Dividing the limits
gives \eqref{eq:moment}.
\end{proof}

The same argument works for conditioning on a class of a prescribed
finite quotient using its joint group \cite[Remark~9.9]{VII}. One then
averages over the joint components projecting to the chosen class.
The calculation of the group and of the Haar integrals is independent
of the equidistribution result.
\subsection{A certificate at the first division-field step}\label{sec:example}

Let $A/\Q$ be the elliptic curve $y^2=x^3-x$ with origin at infinity.
Write $J$ for the action of $(x,y)\mapsto(-x,iy)$ on $V$.
Then $J^2=-I$. Its graph supplies a Hodge tensor in $W_1$ and its
centralizer in $\GL(V)$ is the two-dimensional torus
$T=(\Q[J])^\times$ viewed as an algebraic group. In particular
$\dim D\leq2$.

Here is a check of the lower bound using just two small good primes.
The $2$-adic Tate module is free of rank one over $\Z_2[i]$, with $i$
acting by $J$. Indeed $X^2+1$ is irreducible over $\Q_2$ by
Eisenstein after translation by $1$, so every nonzero element acts
invertibly after inverting $2$. The module is therefore torsion-free
over the discrete valuation ring $\Z_2[i]$, and its $\Z_2$-rank is two.
At $p=17,41$ arithmetic Frobenius fixes $i$, hence acts by a unit in
$\Z_2[i]$. The point counts and Frobenius data are
\[
\begin{array}{@{}crrcc@{}}
\toprule
 p & \#A(\F_p) & a_p & \text{Frobenius on the rank-one module}
      &(\rho_2(\mathrm{Frob}_p)-I)/4\bmod2\\ \midrule
 17&16&2&1\pm4i&i\\
 41&32&10&5\pm4i&1+i\\
 \bottomrule
\end{array}
\]
The counts follow by summing $1+\left(\frac{x^3-x}{p}\right)$ over
$x\bmod p$ and adding one. The determinant is $p$ by the Weil pairing.
On the covariant Tate module, good reduction identifies the
arithmetic Frobenius $F$ with the $p$-power endomorphism. Thus
$\det(1-F)=\#A(\F_p)$
\cite[Ch.~II, Theorem~1.1(a), and Ch.~IV, discussion before Theorem~3.7]{AV}.
Together these give the polynomial $X^2-a_p X+p$ with
$a_p=p+1-\#A(\F_p)$.
The indicated units are its roots.
Both actions are the identity modulo $4$. Their next digits are
independent over $\F_2$ in $\Z_2[i]/2$, which has basis $1,i$ even
though it is not a field. Thus $b_2\geq2$. We obtain
\[
                  [\Q(A[8]):\Q(A[4])]=4,\qquad D=T .
\]
This is a finite witness for the dimension test. The two primes here
supply elements in a specified congruence subgroup using the known
endomorphism.

If the list so far contained only $J\otimes J$, the second test would
still fail. Including $J$ itself makes it pass. Conjugation on
$\Q(i)$ sends $J$ to $-J$, so the two components are defined by
$xJ=Jx$ and $xJ=-Jx$, respectively. The connected monodromy field is
$\Q(i)$. In a unitary symplectic basis the compact representative is
\[
 U=U_0\ \cup\
       \begin{pmatrix}0&1\\-1&0\end{pmatrix}U_0,\qquad
 U_0=\{\operatorname{diag}(z,\bar z):z\bar z=1\}.
\]
Indeed the two eigenlines of $J$ are either preserved or exchanged.
The second component has trace zero. On the first the trace is
$z+z^{-1}$ for uniform $z$ on the circle. Hence the odd moments vanish
and the moment of order $2j$ for $j\geq1$ is
$\tfrac12\binom{2j}{j}$, by taking the constant Laurent coefficient.
If we adjoin the finite quotient for $\Q(i)$, the component already
determines that coordinate. A direct product would give the wrong
conditional moments.

\subsection{A family in which all three factors contribute}\label{sec:familyexample}

In this example both fiber monodromy groups are proper in $M$, and
even together they miss the geometric contribution in \eqref{eq:product}. Over $K=\Q(t)$ let
\[
   E_1:\ y^2=x^3-x,\qquad E_2:\ y^2=x^3+1,\qquad
   A=E_1\times E_2\times E_1^{(t)},
\]
where the third factor is the quadratic twist $t y^2=x^3-x$.
Take the product polarization and the base $S=\Gm$ over $\Q$.
Write $\zeta$ for a primitive cube root of unity. The three
quadratic characters of interest are those of
\[
                              i,\qquad \zeta,\qquad\sqrt t .
\]
They describe conjugation on the order-four operator on the first
factor, on $(x,y)\mapsto(\zeta x,y)$ on the second, and on the
isomorphism $(x,y)\mapsto(x,\sqrt t\,y)$ from the third to the
first, respectively. In the second case the nonidentity automorphism
replaces the operator by its inverse. In the third it changes the
induced homology map by a sign.

The factors are defined over $K$, so monodromy preserves their
summands. These three actions detect the entire component group. To verify this,
identify the third summand in $H_1$ with the first using the isomorphism.
The Galois subgroup fixing the three maps acts in the torus
\[
    \big\{(a,b,a)\in T_1\times T_2\times T_1:
                        \det a=\det b\big\},
\]
where $T_1,T_2$ are the centralizer tori for $\Q(i)$ and $\Q(\zeta)$
on their two-dimensional spaces. Over $\Qbar$ the determinant on each
torus multiplies the two eigenline coordinates, so this torus is
connected of dimension three. It equals $D$. Indeed the Hodge
cocharacter has weights $(1,0)$ in some ordering on each pair of
eigenlines, up to simultaneous sign. The eigenlines of each operator are defined over its quadratic
field. These two fields are linearly disjoint, so rationality of $D$ puts in $D_{\Qbar}$ the
cocharacters obtained by independently interchanging the entries
in either pair, always repeating the first pair on the third factor.
Their span has rank three, as is seen by subtracting each single
interchange from the initial vector. Conversely the maps are Hodge
maps and the determinants agree on $D$ by the polarization.

It follows that
$\kconn K=K(i,\zeta,\sqrt t)$ and $\pi_0(M)\simeq(\Z/2)^3$.
The three characters are independent since $t$ has odd valuation
at zero even after adjoining the constants.
Choose the closed points with $t=2i=(1+i)^2$ and
$t=\zeta=(\zeta^2)^2$. Their residue fields are $\Q(i)$ and
$\Q(\zeta)$, respectively. In both fibers the twist splits, so
neither sees the third character. The first fiber sees only the
second character and the second sees only the first. A geometric
loop around zero changes just the sign of $\sqrt t$. On the cover
adjoining $\sqrt t$ the family is constant. Thus the connected groups
of both fibers in the common marking equal $D$. Changing the sign of
the chosen isomorphism does not change this diagonal torus. Dropping
any one of $B,M_1,M_2$ therefore leaves exactly four of the eight
components.

\section{Limits of the algorithm}\label{sec:limits}

The termination proof gives no practical running-time bound or general
implementation. Two quantities of particular interest are the sizes
of the auxiliary varieties needed for the tensor list and the first
$r$ at which the degree in \eqref{eq:bounds} attains its limiting value.
Even a sharp bound on the second quantity would leave the search for
geometric expressions. An effective size bound on those expressions
in terms of the input equations could change how the two searches are
scheduled. In dimension zero the homology representation and the
compact group are trivial and the field returned is $K$. If a separate
cyclotomic coordinate is retained in that case its closure is $\Gm$.

\section*{AI use and verification}

AI systems were used extensively to develop and check mathematical
arguments, locate and compare sources, write the manuscript and
review it. Separate AI readers examined the proofs by section and
as a whole. The cited preprints are used as literature results.
Their statements and applicability were checked against the versions
specified below. Their full proofs were not independently reproduced.
No human peer review or formal verification of this manuscript is claimed.